\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[left=24mm,right=24mm,top=23mm,bottom=24mm]{geometry}
\usepackage{needspace}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[breaklinks=true,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Removing Privacy and Correctness Errors from Two-Server PIR},pdfauthor={Runsen WANG}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\bits}{\{0,1\}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\adv}{\operatorname{bias}}

\title{Removing Privacy and Correctness Errors\\from Two-Server PIR}
\author{Runsen WANG\thanks{Email: \texttt{wangrs2025@shanghaitech.edu.cn}.}\\[3pt]
\small School of Information Science and Technology, ShanghaiTech University}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study when a fallible, statistically private two-server information-theoretic PIR protocol can be replaced by one with perfect privacy and no correctness error. We allow arbitrary local computation and do not require privacy of the database from the user.

For simultaneous retrieval, let $\epsilon$ be the average correctness error and let $\zeta_A,\zeta_B$ bound the two single-server query distances. Whenever $g=1-2\epsilon-\zeta_A-\zeta_B>0$, we obtain a perfectly private protocol, correct on every fair-coin seed, with both requests still simultaneous. If the shorter original request has $u$ bits and the two answers have $v,w$ bits, the four new message lengths are bounded by $O(\log N/g^2)$ times $(u+\log N,u+\log N,v+1,w+1)$. The key is a fixed coloured matching graph on which, for each database separately, all erroneous edges can be assigned to endpoints with bounded load.

For general fixed-schedule interactive protocols with sufficiently small worst-case errors, a second conversion uses $O(C+\log N)$ bits in total, where $C$ is the original communication, and a constant number of additional messages. It combines transcript-dependent hashing with a two-sided hidden-guess privacy correction. As an application of the first conversion, we characterize the regime $\log C=o((\log\log N)^2)$ by a deletion-resilient condition on a single table of arbitrary answer functions. The characterization is an equivalence of construction goals, not an assertion that this communication regime has been attained.
\end{abstract}

\section{Introduction}
Private information retrieval (PIR) asks a user to obtain a bit $X_i$ from replicated copies of a word $X\in\bits^N$ without disclosing $i$ to an individual server. We study the communication complexity of the ordinary information-theoretic problem with two honest, noncommunicating servers. In particular, we do not require that the user learn only the requested bit. We allow arbitrarily large public descriptions and arbitrary nonlinear functions, and impose no computational efficiency condition.

Recent constructions have brought the communication of simultaneous two-server PIR down to the scale $2^{O((\log\log N)^2)}$. Ragavan's construction and its improved constant appear in \cite[Theorems~5.1 and 5.23]{ragavan}; Ball, Podolskii and Prior give a perfectly private and correct one-round construction in \cite[Theorem~22]{ball}; Zyskind extends the scale to every fixed number of servers, even with privacy against all but one, in \cite[Theorem~1.1]{zyskind}. These constructions suggest a complementary question. Suppose one is looking for a protocol with communication smaller than that of the known constructions. Must the candidate itself have perfect privacy and no error, or can one first design a substantially simpler imperfect protocol and repair its deficiencies afterwards? The cost of such a repair matters: a transformation with polynomial overhead in $N$ would lose the communication scale of interest. This is a question about converting protocols, rather than constructing a particular perfect protocol at a specified cost.

Our first result answers this question for arbitrary simultaneous protocols, even when the correctness guarantee is only an average over the database and target, and the privacy loss need not be negligible. The main obstacle is a distinction between two quantifiers. In an imperfect protocol, each database may have only a small set of bad random seeds, yet these sets can be different for different databases. Their union may contain every seed. Making the sets small by ordinary repetition does not necessarily produce a short list of seeds which works on every database.

There is, however, no need for the servers' answers to be fixed independently of the database: each server already holds the entire word. We exploit this observation. We first represent the queries by edges of a bipartite graph, with one colour for each requested index. We then construct a single larger graph, chosen independently of the word, such that the bad edges at each word can be distributed among their endpoints at a cost of at most fifteen records per vertex. The distribution of records can be completely different at two different words. The queries, and in particular their private marginal laws, do not change. This distinction is the central idea of the simultaneous conversion.

Our second result concerns interactive protocols with small errors. Here a marginal law of the first query is no longer an adequate description of privacy: later messages may depend on replies already received. A useful starting point is that a replicated server, knowing the word, can simulate the original protocol on any proposed user tape. Sending the actual tape to that server would allow it to detect errors, but could also identify the target. Instead, the user sends a short hash, whose length is chosen from the server's local transcript. A rare fallback to the other server then ensures exact correctness. In a second step we cancel the remaining leakage by an exact mixture of ordinary and corrective incoming streams. Replication permits a server to compute the required distributions for the opposite server; interaction permits the client to replay those streams without requiring them to occur jointly in an original execution.

Finally, the first reduction permits a characterization in terms of just one answer table. In the characterization the joint query generator is absent, and the other server's possible replies are lists of examples from that same table together with database bits. A deletion condition, rather than a condition on an average fraction of good pairs, captures the existence of balanced query distributions. A mutual-information increment gives necessity, and linear-programming duality gives sufficiency.

\paragraph{Organization.} After stating the model and the two reductions, we review related work. Sections~\ref{sec:base} and~\ref{sec:lift} prove the simultaneous conversion; Section~\ref{sec:consequences} explains its implication for the one-short-query setting and the limitation of direct repetition. Sections~\ref{sec:short-tapes}--\ref{sec:privacy-repair} prove the interactive conversion in three stages. The one-table criterion, together with both directions of its equivalence, appears in Section~\ref{sec:one-table}. The two reductions can be read independently of each other.

\subsection{Model and statements}
All logarithms are base two except $\ln$. Write $[N]=\{1,\ldots,N\}$, $n=\ceil{\log N}$, and assume $N\ge2$. For a fixed $X$ and target $i$, a server's view includes its input, all of its random coins (including any common server tape), and every incoming and outgoing message on its private link. Random tapes are independent of the inputs; the user's tape is independent of the servers' tapes. The two servers have independent private tapes and may also have an independent common tape known to both. The simultaneous result also permits arbitrary correlation of the two server tapes. Public tables are fixed before the database is given; there is no database-dependent advice or uncharged user setup. In the interactive model the order of senders, recipients and the lengths of messages are public and fixed, so the lengths and timing do not themselves convey additional information. Zero-length messages can be omitted. Deterministic strategies are total functions on local histories; any behavior on previously unreachable histories can be specified arbitrarily.

For probability laws $P,Q$ on a finite set we use
\[
 \TV(P,Q)=\tfrac12\sum_x|P(x)-Q(x)|=\max_E|P(E)-Q(E)|.
\]
A protocol is perfectly private if, for every fixed $X$, the two view laws at each individual server agree for every pair of targets. By exact correctness we mean that the client outputs $X_i$ for every $X,i$ and every possible finite fair-coin seed of the constructed protocol. All four communication lengths are worst-case bit lengths; in the simultaneous setting there is one request and one reply per server, and in the interactive setting they are the totals in the four directions.

For the simultaneous theorem we will count error under a uniform pair $(X,i)$, with all protocol randomness included, but bound privacy distances for every pair of targets. For the interactive theorem both input guarantees will be worst-case over fixed words and targets (or pairs of targets for privacy). In both constructions exact correctness refers to \emph{all} words, targets and seeds. The assumption that the servers have the same word, and the absence of database privacy from the user, will be used throughout.

\begin{theorem}[Simultaneous conversion]\label{thm:sim}
Let a simultaneous two-server bit PIR protocol have request lengths $u_A,u_B$, answer lengths $v,w$, and error $\epsilon$ averaged over independent uniform $X\in\bits^N$, $i\in[N]$, and all its coins. For $s=A,B$ let $\zeta_s$ bound the maximum, over pairs of targets, of the TV distance between the complete query marginals at $s$. Set
\[
 u=\min(u_A,u_B),\qquad g=1-2\epsilon-\zeta_A-\zeta_B.
\]
If $g>0$, there is a simultaneous perfectly private, exactly correct two-server protocol with deterministic replies, using a fixed finite fair-bit seed. Its four lengths are bounded componentwise by
\begin{equation}\label{eq:sim-cost}
 O\!\left(\frac{n}{g^2}\right)(u+n,\ u+n,\ v+1,\ w+1).
\end{equation}
The constants are absolute. No linearity, efficiency or bound on the longer input request is required.
\end{theorem}
In the simultaneous model, marginal query distances are bounded by full-view distances; the output protocol has equality of full views, not merely a bound on query distances. The theorem may also be used for a finite distribution of abstract request and decoding plans, whether or not its probabilities admit an exact fair-bit sampler. The output itself does admit such a sampler.

\begin{theorem}[Interactive conversion]\label{thm:interactive}
Let a fixed-schedule two-server bit PIR protocol have total communication $C$, maximum full-view distance $\zeta$ (over both servers, all fixed databases and pairs of targets), and maximum correctness error $\epsilon$ (over databases and targets). With $D=2^n$, suppose
\begin{equation}\label{eq:repair-threshold}
 \zeta\le 2^{-8}D^{-2},\qquad \epsilon\le 2^{-18}D^{-7}.
\end{equation}
There is a perfectly private, exactly correct protocol with deterministic servers and a fixed finite fair user tape, whose total communication is $O(C+n)$. It uses the original message schedule as a subsequence and adds only a constant number of messages. In general it is interactive, even if the original protocol is simultaneous.
\end{theorem}

The cost in Theorem~\ref{thm:interactive} includes messages that convey random indices and replay streams. It does not conceal extra communication in an uncharged choice of random tape. In fact $n=O(C+1)$ under its hypotheses, so its total overhead is a constant factor. Theorem~\ref{thm:sim} has a different advantage: it keeps both requests simultaneous, and it applies when the net advantage is positive rather than requiring small worst-case errors. Neither theorem preserves restrictions on the form of the answers or the running time of the protocol.

\subsection{Relation to prior work}\label{sec:related}
There is a classical connection between PIR and locally decodable codes (LDCs). Goldreich, Karloff, Schulman and Trevisan \cite[Lemma~7.1, version dated 17 March 2002]{gkst} turn a statistically private simultaneous PIR protocol with bounded worst-input error into a smooth two-query code over the answer alphabet. Their construction balances access probabilities by duplicating symbols and sacrificing a controlled amount of success. We use a related marginal-truncation idea, but we need an exact, database-independent matching of query names with a bound depending only on the shorter original request. The subsequent graph construction removes all remaining errors on uncorrupted answer tables rather than merely obtaining smooth access with positive success probability. \par Bri\"et, Dvir and Gopi \cite[Definition~1.10 and Lemma~1.11]{bdg} study average-case smooth decoding and convert it to worst-case local decodability, with a loss in message dimension. Our conversion keeps the original database and achieves exact decoding in the absence of corruption, with a growing answer alphabet. Grigorescu, Kumar, Manohar and Mon \cite[Theorem~5.2]{gkmm} remove completeness error from linear relaxed LDCs without increasing the number of probes; their linear-code and relaxed-decoding assumptions are different from ordinary PIR with arbitrary answers. Ragavan's \cite[Lemma~10.3]{ragavan} also obtains perfectly smooth exact decoding from already perfect linear PIR with XOR reconstruction. Since our output may have a growing alphabet and nonlinear answers, lower bounds restricted to binary linear or relaxed LDCs do not automatically apply to it.

Ishai and Kushilevitz \cite[Lemma~1 and Section~6, especially Remark~5]{ik} use finite sampling to shorten randomness in information-theoretic protocols and discuss replacing server randomness by randomness sent by the user. We use this principle in the interactive reduction, preserving pairwise TV of complete local views, including the observed tapes. \par The exact privacy correction is closely related to Grinko's hidden-guess repair for disclosure of a bit \cite[Lemma~7]{grinko} and its classical form in Bogner and Verduyn Lunel \cite[Theorem~2 and Section~4]{bogner}. The latter gives a generic perfect classical one-bit conditional disclosure of secrets (CDS) protocol with overhead linear in the bit length of the predicate inputs, starting with small constant errors. Its correctness repair can fix tapes by a union bound over authorized input pairs; its privacy repair hides the branch of a correction mixture from the referee. In replicated PIR the database is itself a long input, the client does not know it, and there are two separate observers whose complete adaptive views must both be independent of the target. Our interactive reduction uses a database-dependent error detector and a separate guess at each server, with the correction for a server supplied by the opposite server. The resulting bound is in terms of $C$ and the address length, under the small-error hypotheses of Theorem~\ref{thm:interactive}. In particular we do not obtain a simultaneous constant-factor conversion by applying a CDS result.

The information increment used for the single-table characterization is adapted from Ragavan \cite[Remark~11.10]{ragavan}, which treats a scheme with one unrestricted server and a restriction involving linear information at the other server. We use an increment in mutual information for arbitrary functions, and combine it with a deletion criterion and fractional query balancing. This gives a communication-scale equivalence without a linear reconstruction hypothesis. It is not a construction meeting the smaller scale; the related open questions about two-server communication are discussed in \cite[Section~12]{ragavan}. We do not make a priority claim based on the absence of a particular reduction in these references.

\section{Simultaneous conversion: a balanced base protocol}\label{sec:base}
The proof of Theorem~\ref{thm:sim} has two main steps. We first obtain a small worst-input error protocol whose query graph consists of a perfect matching for each target, on a common power-of-two number of slots. Then we replace its graph by a larger graph in which errors can be assigned to endpoints with bounded load, simultaneously for all words. The first step by itself does not give zero error.

A bit prediction $Y$ has signed score $(-1)^{X_i+Y}$, so its expected score is $1-2\Pr[Y\ne X_i]$. We will also use a randomized decoder with score zero, obtained by guessing a fair bit independently of the database. Throughout this section all answer tables and decoders are public functions, not additional information sent during a retrieval.

The signed score is convenient because it is additive under mixtures. In particular, if we discard part of a query law and replace it by an equally large part on which the user guesses, only the discarded mass can reduce the score. This gives exactly the subtraction by $\zeta_A+\zeta_B$ in the definition of $g$, rather than twice that amount.

\begin{lemma}[Balancing and plans]\label{lem:plans}
Under the hypotheses of Theorem~\ref{thm:sim}, after swapping roles if needed so that $B$ has the shorter request, there is a finite distribution of plans $s$, independent of the database. Each plan specifies an $A$ answer function $A_s:\bits^N\to\bits^v$, a name $q_i(s)\in\bits^u$ for every $i\in[N]$, and a deterministic decoding function for every $i$. There is one common table $B_q:\bits^N\to\bits^w$. For every $i$ the law of $q_i(s)$ is the same. The mean signed score, over a uniform word, uniform target and random plan, is at least $g$.
\end{lemma}
\begin{proof}
Fix both server tapes jointly for at least their original mean success; in the simultaneous model the requests are drawn independently of the server tapes. Thus the original query laws have not changed. For each target let $\mu_i$ denote the joint law of both queries and the decoding state. We can regard the state as a Boolean function of the two answers (including any coins needed for decoding), so the relevant sets are finite. Fix the two reference query marginals $\alpha,\beta$ at one target.

Think of the two marginals as prescribed capacities, each of total mass one. We want to retain as much of each joint experiment as possible while fitting under both capacities. The repair is performed on query names, not on database-dependent events.

Remove mass from $\mu_i$ over every $A$ name whose marginal exceeds $\alpha$, to reduce the marginal to at most $\alpha$ pointwise. The removed mass is exactly the sum of positive marginal excesses, at most $\zeta_A$. Then trim excesses at the $B$ marginal relative to $\beta$. This removes at most $\zeta_B$: the first deletion could only have decreased the $B$ marginal. Let $\nu_i$ be the resulting subprobability law, of mass $1-\delta_i$. Its two marginal deficits from $\alpha,\beta$ each have mass $\delta_i$. Add a coupling of these deficits (their product divided by $\delta_i$ if $\delta_i>0$), using a fair independent guess as the decoder on the added part. Both resulting marginals are now exactly $\alpha,\beta$. Deleting a mass $\delta_i$ can decrease the signed score averaged over $X$ by at most $\delta_i$, since each score lies in $[-1,1]$; the added mass contributes zero. The mean signed score of the new experiments is therefore at least $1-2\epsilon-\zeta_A-\zeta_B=g$.

We next package the balanced experiments in a form in which the longer request can be ignored. Sample one $A$ name with law $\alpha$. Given this name, for every target independently sample the conditional $B$ name and decoding function in the balanced experiment, including the coin of a fair guess where needed. These data constitute a plan $s$. It has a single $A$ answer function and its $i$th component has exactly the balanced law at target $i$. In particular the $B$ name always has law $\beta$. There is no need to charge or even retain the original length of the $A$ name in the following construction; only its function and the decoder are used.
\end{proof}

A plan may be very large as a public object: it describes what to do for every target, all with the same left answer function. Its value is that a short name for a sampled plan will eventually replace the original left request. We next arrange that both sides use equally likely short names and that the error is small at every input.

\begin{lemma}[Power-of-two matching representation]\label{lem:base}
If $g\ge 1/N$, there exist $M=2^m$ slots on each side, deterministic reply tables of widths $v_0,w_0$, and permutations $\pi_i:[M]\to[M]$, with public decoders $d_{i,s}$ for every target and left slot. Asking $s$ and $\pi_i(s)$ for uniform $s\in[M]$ has error at most $2^{-12}$ for every fixed $X,i$, and
\begin{equation}\label{eq:base-cost}
 m=O((u+n)/g^2),\qquad v_0=O(v/g^2),\qquad w_0=O(w/g^2).
\end{equation}
\end{lemma}
\begin{proof}
Use the plans of Lemma~\ref{lem:plans}, with the shorter name on the right.

\paragraph{From average to worst-input advantage.} First symmetrize a plan by a relabelling consisting of a uniform permutation $\tau$ of $[N]$ and a uniform mask $b\in\bits^N$. Define $Y_{\tau(j)}=X_j\oplus b_j$. Retrieve position $\tau(i)$ in $Y$ and XOR $b_i$ into the prediction. For any fixed $X,i$ the transformed pair $(Y,\tau(i))$ is an independent uniform word and position. Thus the expected signed score over relabellings and plans is at least $g$.

The mask is what makes the transformed word uniform even when the original word is fixed, and the permutation is what makes the transformed target uniform. Neither transformation alone would in general be sufficient. The final XOR returns a prediction for the original rather than the masked bit.

Only a short index of the relabelling needs to be transmitted. For a fixed $X,i$ average the signed score over the plans first, obtaining a function of the relabelling with values in $[-1,1]$. Choose $2^h$ independent relabellings, where $2^h$ is the smallest power of two at least $32(N+\ln N+1)/g^2$. Hoeffding's inequality bounds the probability that the sample mean falls below $g/2$ by $\exp(-2^h g^2/8)$. A union bound over the $N2^N$ pairs $(X,i)$ gives positive probability that none fails. Fix such a public list. Since $g\ge 1/N$, $h=O(n)$. In the new random plan draw its list index uniformly and independently of the original plan. A right name consists of the list index together with $q_{\tau(i)}(s)$; for every fixed list index this name's second component has the common law $\beta$. The full right-name law is consequently independent of $i$. The left function includes the relabelling and the original $A$ function.

\paragraph{Amplifying the advantage.} Now draw an odd number $l$ of independent such plans, with independent relabellings, and take a majority of their predictions. Each prediction at a fixed $X,i$ is correct with probability at least $1/2+g/4$. For $l\ge 8g^{-2}\ln(2^{18})$, Hoeffding bounds the majority error by $2^{-18}$. We may take $l=O(g^{-2})$. The concatenated right name has width $u'=l(u+h)$ and common law $\beta'$ at every target. The two answers have widths $lv,lw$; the concatenated object is again a plan with one left answer function and a target-dependent right name and decoder.

\paragraph{Making the queries uniform slots.} Sample $M=2^m$ independent concatenated plans, treating duplicate plans as distinct slots. We choose $m=64+2(n+u')$. For every fixed $X,i$ the empirical fraction of errors is at most $2^{-16}$ except with probability at most $\exp(-2M\,2^{-34})$, by Hoeffding and the gap between $2^{-18}$ and $2^{-16}$. For a fixed $i$ and any subset of the $2^{u'}$ possible right names, the empirical probability differs from $\beta'$ by at most $2^{-16}$ except with probability at most $2\exp(-2M\,2^{-32})$. Union bounds over $N2^N$ error tests and $N2^{2^{u'}}$ subset tests give a total probability less than one for these choices of $m$. Hence there is a single list of $M$ slots for which, simultaneously,
\begin{align*}
 \text{empirical error}(X,i)&\le 2^{-16} &&\text{for all } X,i,\\
 \TV(\widehat\beta_i,\beta')&\le 2^{-16} &&\text{for all } i.
\end{align*}
The construction fixes that list before receiving the actual word. It does not require the plan distribution to be exactly dyadic.

The two families of tests play different roles. The first keeps decoding accurate after replacing a probability law by a finite list. The second makes the right-name multiplicities nearly independent of the target. Its alphabet is of size $2^{u'}$, not the number of possible long left names; this is why the resulting slot width depends on $u$ rather than on the longer original request.

Make a right slot list by taking the empirical right names at one reference target, with their multiplicities.

There is a slot for each occurrence, so two slots with the same right name remain distinct. At each target we can use the same list of right slots, even though the sampled plans may have slightly different name multiplicities. At target $i$, match left slots to right slots of the same name as far as possible, separately for every name. The unmatched proportion is exactly the TV distance between the two empirical laws, at most $2^{-15}$. Match the remaining slots by an arbitrary bijection. This produces the permutation $\pi_i$. Use the sampled plan's decoder on each left slot, even on an unmatched slot where its intended right name was changed. Counting every such slot as erroneous, the error is at most $2^{-16}+2^{-15}<2^{-12}$. The left function at a slot is its concatenated function; the right function is determined by the name in the reference list. The widths $v_0=lv$, $w_0=lw$ and $m$ satisfy \eqref{eq:base-cost}. If we had interchanged the original roles, interchange them back, invert all permutations and index decoders by the new left slot; the error counts remain the same.
\end{proof}

The empirical step is important for asymmetric queries. Sampling both marginal query distributions directly on their full original alphabets would introduce a dependence on the longer request. Instead, the left sample index identifies an entire collection of possible readings, while only the shorter right name requires a marginal approximation.

For the remaining proof of Theorem~\ref{thm:sim} assume $g\ge1/N$. If $0<g<1/N$, the claimed bound is achieved by having one server return the whole database and the other return an empty answer. In this case $n/g^2>N$, and the claimed answer bound includes an additive unit even if an original answer width was zero. This also covers any degenerate original alphabet; the new queries can be constant. The conclusion therefore follows for small $g$ without invoking the matching construction.

\section{Simultaneous conversion: a graph valid for every word}\label{sec:lift}
Take the matching protocol from Lemma~\ref{lem:base} with left and right slot sets $[M]$. Denote its answer functions by $A_s(X),B_t(X)$ in the original order of servers, and let
\[
 E_{X,i}=\{s\in[M]:d_{i,s}(A_s(X),B_{\pi_i(s)}(X))\ne X_i\}.
\]
For every word and target, $|E_{X,i}|\le 2^{-12}M$. The corresponding erroneous right slots are $\pi_i(E_{X,i})$ and have the same size. These sets can depend arbitrarily on $X$. We construct a new query graph with a different alignment for each target. Its correction assignment, but not its edges, will depend on the word.

It is useful to state what we need from the graph before choosing its parameters. Ideally, if a query is wrong on a particular word, one endpoint of its edge should report the correct bit. This is affordable only if the corrections can be distributed so that no vertex has too many. A small total fraction of bad edges is not sufficient: the bad edges could be concentrated on a small, dense region of the graph. We will prevent such a region by making small vertex sets sparse and preventing long simple paths of bad edges. Together these properties will imply a uniform bound on the load of an endpoint.

\subsection{The lifted matching graph}
Set
\begin{equation}\label{eq:graph-params}
 k=8n,\qquad p=256k,\qquad \ell=pm+128(n+1),\qquad d=pm+\ell,\qquad Q=2^d.
\end{equation}
There exist $k$-subsets $S_1,\ldots,S_N$ of $[p]$ with $|S_i\cap S_j|<k/4$ whenever $i\ne j$. Indeed, for independent uniform $k$-subsets, conditional on the first, the probability of containing a particular $k/4$-subset of it is at most $(k/p)^{k/4}$. A union bound over such subsets gives
\[
 \binom{k}{k/4}(k/p)^{k/4}\le 2^k 2^{-2k}=2^{-k}.
\]
A union bound over at most $N^2/2$ pairs is less than one because $k=8n$. Fix a choice of these subsets.

The subset $S_i$ determines which repetitions the user will actually decode for target $i$. Each server will return all $p$ base answers, but the user will use only the $k$ aligned ones. The small intersections will be important when a walk changes colour: the alignment used for the arriving edge then specifies only a small part of the coordinates relevant to the next edge. If all colours used the same coordinates, this independence argument would fail.

The left and right vertices each have the form
\[
 a=(a_1,\ldots,a_p,z)\in[M]^p\times[2^\ell].
\]
We identify their names with $d$ bits.

The first $p$ coordinates identify base slots; the auxiliary coordinate $z$ carries no base answer of its own. It increases the size of each fibre, leaving sufficient freedom to choose sparse matchings without increasing the number of base answers sent. For each colour (target) $i$, partition the left side into fibres by the ordered tuple $(a_j)_{j\in S_i}$, with coordinates in increasing order. The corresponding right fibre is prescribed by $b_j=\pi_i(a_j)$ for $j\in S_i$. Each fibre has size
\begin{equation}\label{eq:fibre}
 F=2^\ell M^{p-k}=2^{d-km}\ge 2^{d/2}.
\end{equation}
Independently for every colour and every left fibre, choose a uniform bijection to the corresponding right fibre. Thus the edges of a colour form a perfect matching. Different colours may produce parallel edges; we regard these as different edges of a bipartite multigraph. We shall show that the random graph has a good realization and fix it publicly, independently of $X$.

In the resulting query protocol the user chooses a uniform left vertex and sends its name to $A$ and the name of its matched right vertex of colour $i$ to $B$, simultaneously. Each server can return the $p$ base answers at its own coordinates. For the $k$ aligned coordinates, the client has a correct input pair for the base decoder. It takes the majority of those $k$ predictions, with a fixed tie-breaking rule. For fixed $X$, call an edge \emph{bad} if this majority is wrong. The badness predicate for colour $i$ is a deterministic function of either endpoint and $X$: on the left the base error indicators are membership in $E_{X,i}$, and on the right they are membership in $\pi_i(E_{X,i})$. Moreover badness implies that at least $k/2$ of the selected coordinates are erroneous. In particular, any test of badness at an already exposed vertex does not require revealing a new edge of the matching.

\subsection{Two uniform graph properties}\label{sec:graph-properties}
Let $r=N+d$. We prove existence of a realization with the following two properties:
\begin{enumerate}
 \item[(I)] No set of $s$ vertices with $1\le s\le 2r$ spans at least $4s$ edges of the full graph, counted with multiplicity.
 \item[(II)] For every $X\in\bits^N$ the subgraph consisting of bad edges has no simple path of $r$ edges.
\end{enumerate}
A simple path here has all its vertices distinct. Both properties refer to a single realization of the graph. The second quantifies over all $2^N$ databases; it is not a high-probability statement at a fixed database.

The roles of the two properties are complementary. Property (I) is a statement about the entire query graph and is independent of the database. Property (II) depends on the bad-edge sets, but will hold for all databases at once. In the peeling argument below, (II) bounds the size of the active search stack, while (I) bounds how many edges can fit into the set of vertices examined so far.

\paragraph{Small-set sparsity.}
Fix $s\le 2r$. Specify the $s$ vertices and $4s$ distinct coloured edge prescriptions with endpoints among those vertices. There are at most $(2Q)^s(Ns^2)^{4s}$ choices. A prescription inconsistent with the fibre constraints or with a matching has probability zero. For any other specification, within one fibre bijection, $j$ prescribed pairs have distinct left endpoints and distinct right endpoints and have probability $1/(F)_j$, where $(F)_j=F(F-1)\cdots(F-j+1)$. Independence holds between the different fibre bijections. Since $j\le 4s\le 8r\le F/2$, the probability of all prescriptions is at most $(2/F)^{4s}$. This counts parallel edges as distinct prescriptions precisely when their colours differ. Consequently the failure probability for size $s$ is at most
\begin{equation}\label{eq:sparse-prob}
 (2Q)^s(Ns^2)^{4s}(2/F)^{4s}.
\end{equation}
Here $d\ge256$, $n\le d/128$, and $\log(2r)\le 2+n+\log d\le d/16$. These follow from \eqref{eq:graph-params}, using $N\le2^n$ and $\log d+2+d/128\le d/16$ for $d\ge256$. They also imply $8r\le F/2$ by \eqref{eq:fibre}. Using $\log F\ge d/2$, the base-two logarithm of \eqref{eq:sparse-prob} divided by $s$ is at most
\[
 5-d+4n+8\log s\le 5-d+4n+d/2\le -d/4.
\]
The sum over $s\ge1$ of $2^{-ds/4}$ is less than $1/4$. Thus property (I) holds with probability greater than $3/4$.

\paragraph{Bad paths, in either direction of traversal.}
Fix one word $X$, a starting vertex and a sequence $(i_1,\ldots,i_r)$ of colours. If this sequence specifies a simple path then consecutive colours differ, since each colour is a matching. Expose successive edge destinations from the random fibre bijections, stopping if a vertex is repeated. A walk can traverse edges in either direction; a query to the inverse of a uniform bijection is governed by the same law as a query to the bijection itself.

Condition on the entire revealed past at a step for which the vertices so far are distinct. The required entry in the outgoing colour's matching is unexposed. The current vertex was fresh when it was reached, and the outgoing colour is different from the one just used to reach it. Earlier exposures of the same matching therefore have not specified the edge at this vertex, in either direction. A uniform bijection conditioned on its exposed pairs is a uniform bijection on its unused endpoints. Its destination is uniform in the appropriate fibre with at most $r$ endpoints removed.

There are two distinct exclusions here. Some destinations have already been paired in this particular fibre bijection, so they are absent from its conditional sampling space. Other destinations might have been visited by the walk through different matchings, so arriving there would make the path non-simple. We do not need to estimate the conditional probability of badness after removing this second class: it is enough to bound the joint event of arriving at a fresh vertex and having a bad next edge. The current colour's badness, and any earlier badness tests, are determined by already exposed vertices and impose no further restrictions on the unexposed entries.

Consider the destination of the $j$th edge ($1\le j<r$), and test whether the \emph{next} edge, of colour $i_{j+1}$, is bad. In the complete fibre of the arriving colour $i_j$, exactly the coordinates in $S_{i_j}$ are fixed. Outside that set the coordinates are independent uniform slots. Fewer than $k/4$ of the next colour's $k$ selected coordinates are fixed, regardless of their actual values. In order that its majority be wrong, at least $k/4$ of the unfixed selected coordinates must belong to the erroneous set for $X,i_{j+1}$ on that side. The set is $E_{X,i_{j+1}}$ for a left destination or $\pi_{i_{j+1}}(E_{X,i_{j+1}})$ for a right destination. Both have density at most $2^{-12}$. Under the uniform law on the full fibre, a union bound over subsets of selected coordinates gives probability at most
\begin{equation}\label{eq:local-bad}
 2^k(2^{-12})^{k/4}=2^{-2k}.
\end{equation}
The actual conditional distribution is uniform on the full fibre minus the already used endpoints. Hence the conditional probability of the joint event that the destination is fresh and the next edge is bad is at most
\begin{equation}\label{eq:step}
 \frac{F}{F-r}\,2^{-2k}\le 2^{1-2k}.
\end{equation}
Crucially, we do not claim this bound after conditioning on the destination being fresh. Freshness is part of the event being bounded, and the denominator accounts only for endpoints unavailable because of previously exposed matching pairs. Revealing whether the next edge is bad uses only the newly exposed vertex and the fixed word, and does not expose that edge itself.

Iterating \eqref{eq:step} charges $r-1$ tests (the first edge is not charged), so a fixed start and colour sequence yield a simple bad path with probability at most $(2^{1-2k})^{r-1}$. In the final exposure we can discard the freshness condition for an upper bound. A union bound over all words, starts and sequences gives
\begin{equation}\label{eq:all-words}
 \Pr[\text{(II) fails}]\le 2^N(2Q)N^r(2^{1-2k})^{r-1}<1/4.
\end{equation}
For the last inequality, its logarithm is at most $r+1+nr+(1-16n)(r-1)=(2-15n)r+16n$, since $N+d=r$ and $k=8n$. This is less than $-2$ for $n\ge1$ and $r\ge258$. Notice that the factor $2^N$ is absorbed by the number of steps in a witness path, rather than by repeating the actual retrieval $\Theta(N)$ times. This is the reason the graph can work simultaneously for all words with short answer vectors.

The union of the two failure events has probability less than $1/2$. Fix a graph satisfying (I) and (II). Its existence uses neither independence of the errors at different words nor any linear structure of the base answers.

\subsection{Assigning all bad edges to endpoints}
\begin{lemma}[Bounded correction load]\label{lem:peel}
For every fixed word, the bad-edge multigraph of the chosen graph has an assignment of its edges to their endpoints such that each vertex is assigned at most $15$ edges.
\end{lemma}
\begin{proof}
We show that every nonempty subgraph of the bad graph has a vertex of degree at most $15$, counting multiplicities. Suppose instead there were a subgraph of minimum degree at least $16$. By (I) it has more than $2r$ vertices: otherwise its edge count is at least eight times its vertex count. Run depth-first search (DFS) on this subgraph, starting a new component when necessary. At the instant exactly $r$ vertices have finished, let $U$ be the set of finished vertices together with the DFS stack. The stack is a simple path, and has at most $r$ vertices by (II). Thus $|U|\le 2r$.

It is not necessary that the whole bad component be small. The search provides a small set containing $r$ vertices for which all incident edges of the subgraph have already been accounted for. Every neighbour of a finished vertex is either finished or on the stack, because DFS finishes a vertex only after visiting all its neighbours. All edges incident to the $r$ finished vertices are therefore spanned by $U$. These edges number at least $16r/2=8r\ge 4|U|$, where division by two accounts for possible double counting of an edge. This includes parallel edges and contradicts (I).

Peel a vertex of degree at most $15$ at a time, assigning each of its remaining incident edges to it and removing those edges. Fix an order for breaking ties. This gives the required deterministic assignment as a function of the word.
\end{proof}

The two servers each know the full word and the public graph, so each can compute the same assignment independently. A vertex's answer consists of its $p$ base answers followed by $15$ padded records. Each record contains a colour label $i$ and the actual bit $X_i$ of a bad edge assigned to that vertex; unused records have a null label. There is at most one edge of any colour incident to any vertex, so a record of the requested colour at either endpoint certifies exactly the edge used by the user. The client takes that record's bit if present, and otherwise uses the majority of the $k$ aligned base readings. Every bad edge has a record at one endpoint, and every other edge has a correct majority. Therefore decoding is correct on all words, targets and $d$-bit choices of left vertex.

The privacy argument uses the entire vertex, not the distribution of an individual coordinate. Each target's full matching is a permutation between the two vertex sets. Both names are therefore uniform on their respective sides. Each server's entire view, including the corrective records it produces, is a deterministic function of its own uniform name and the fixed word. This proves perfect privacy. The corrective records need not be private from the client; ordinary PIR permits the disclosure of additional bits.

\subsection{Communication and completion of the proof}
The four widths, with padded records, are exactly
\begin{equation}\label{eq:lift-cost}
 \bigl(d,\ d,\ pv_0+15(\ceil{\log(N+1)}+1),\
                pw_0+15(\ceil{\log(N+1)}+1)\bigr).
\end{equation}
By \eqref{eq:graph-params}, $p=O(n)$ and $d=O(n(m+1))$. Substituting \eqref{eq:base-cost} proves \eqref{eq:sim-cost}. Both queries are sent before either reply is received, and the client needs exactly $d$ independent fair bits in this construction. This completes the proof of Theorem~\ref{thm:sim}.

There is no assertion of an efficient graph construction or an efficient reply algorithm. The matching graph can be represented explicitly by its $N$ matchings; each server may examine all edges and run the peeling algorithm on the bad graph at the actual word. All empirical tables and matchings can be fixed nonuniformly, or obtained by finite search over the appropriate finite tables once the required base guarantees hold. In particular, the graph does not constitute database-dependent advice to the client. The large size of these public descriptions is outside the communication measure.

\section{Consequences and a limitation of direct repetition}\label{sec:consequences}
Define $P(N)$ to be the least total communication of a simultaneous perfectly private, exactly correct bit PIR protocol in our model. For a fixed $0<g\le1$, let $W_g(N)$ be the least value of $u+v+w$ of any simultaneous protocol of net advantage at least $g$, with $u$ the shorter request length and the other request uncharged. This is an optimization over arbitrary protocols, not over linear ones.

\begin{proposition}\label{prop:one-short}
For every such $g$,
\begin{equation}\label{eq:oneshort}
 W_g(N)=\Omega_g(\log N),\qquad W_g(N)\le P(N)\le O_g(\log N)W_g(N).
\end{equation}
More precisely, any simultaneous protocol of net advantage at least $g$, with the shorter request on side $B$, satisfies
\begin{equation}\label{eq:entropy-short}
 v+2^u w\ge N\bigl(1-h_2((1-g)/2)\bigr),
\end{equation}
where $h_2$ is the binary entropy function.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:plans}, and fix one plan attaining mean signed score at least $g$ over uniform $X,i$. This fixes all decoding randomness for every target. Given the single $A$ answer and the vector of all $2^u$ possible $B$ answers, a deterministic predictor can compute a prediction for every coordinate of $X$. Let $Z$ be this vector of answers, of length $v+2^u w$, and let $e_i$ be the error probability of the $i$th predictor over uniform $X$. Then $\bar e=N^{-1}\sum_i e_i\le(1-g)/2$. The binary entropy inequality $H(X_i\mid Z)\le h_2(e_i)$ follows by conditioning on the predictor's error bit. By subadditivity of conditional entropy and concavity of $h_2$,
\[
 N-H(Z)\le H(X\mid Z)\le\sum_i h_2(e_i)
 \le N h_2(\bar e)\le N h_2((1-g)/2).
\]
This gives \eqref{eq:entropy-short}. Since $v+2^u w\le 2^{u+v+w}$ for nonzero integer $u+v+w$ (use $v+w\le 2^{v+w}$), it follows that $W_g=\Omega_g(\log N)$, with the small finite range absorbed using $W_g\ge1$. The first inequality comparing the optima is immediate from the definitions. Theorem~\ref{thm:sim} bounds the perfect communication by $O_g(n(W_g+n+1))$; absorb $n+1$ using the lower bound just proved.
\end{proof}

In particular, allowing the longer request to be arbitrarily large is harmless for the question of whether $\log C=o((\log\log N)^2)$ can be achieved, even with a net advantage $g$ depending on $N$ such that $\log(1/g)=o((\log\log N)^2)$. This assertion follows directly from \eqref{eq:sim-cost}; it does not depend on the fixed-$g$ constants in Proposition~\ref{prop:one-short}.

\paragraph{Why a short list of repeated seeds need not suffice.}
Take any perfect simultaneous protocol and append the same independent uniform $b=10n$ bit tag to both requests. For $K=\floor{(N-1)/b}$, interpret the first $Kb$ coordinates of $(X_j\oplus X_N)_{j<N}$ as a list of $K$ tags (repetitions permitted). Both servers replace their replies by fixed strings of the original widths whenever the appended tag occurs in this list. Otherwise they run the original protocol, and the client uses its original decoder, ignoring the tag. Marginal queries remain perfectly private and, at every $X,i$, the probability of an erroneous output is at most $K2^{-b}$.

For any preassigned list of at most $K$ direct repetition seeds, their tags can all be embedded in the $K$ blocks by choosing $X$ appropriately. This statement holds for any chosen target and any fixed values of the other components of the seeds. The complemented word $\overline X$ has the same block list, since $\overline X_j\oplus\overline X_N=X_j\oplus X_N$. The entire answer list is consequently the same fixed strings on both words, while the desired bits differ. No deterministic decoder of those repetitions can always be correct on both words; the same conclusion applies to each fixed seed of a randomized decoder. For large $N$, $K$ is of order $N/\log N$. This example only excludes a short, database-independent list of \emph{direct} repetitions on the original word as a general correctness proof. It is not a communication lower bound for conversions that change the queries or answer functions. The graph and correction records in Section~\ref{sec:lift} do precisely that.

\section{Interactive conversion: shortening the random tapes}\label{sec:short-tapes}
We turn to Theorem~\ref{thm:interactive}. Its proof consists of three reductions. First we bound the number of random bits actually used by the user after moving all server randomness to the user. Second we make correctness exact at the price of a small increase in leakage. Finally we remove that leakage. The order of these steps is essential: the privacy correction sometimes invokes the original protocol, so that protocol must already be correct on every seed.

The full-view condition is important in the first reduction. If a tape is visible to a server, approximating the unconditional distribution of its message transcript is not sufficient. We must approximate the transcript laws conditional on that tape, in an averaged TV sense. The following finite sampling argument makes this explicit.

One way to view the sampling step is as a compression of randomness, not as a derandomization of correctness. It retains the original probability guarantees up to a small additive loss. The new tape length is controlled by communication and by the number of input bits through $\log N$, even if the old protocol uses an arbitrarily long tape.

\begin{lemma}[Finite tape reduction]\label{lem:tapes}
Let the input protocol to Theorem~\ref{thm:interactive} have worst errors $\epsilon,\zeta$ as in that theorem. Put
\[
 \rho=2^{-22}D^{-8},\qquad b_0=4C+64n+256.
\]
There is a protocol with deterministic servers, at most $4b_0$ bits of independent fair user randomness, the old message schedule preceded by at most two uploads of length $2b_0$ each, and worst correctness error and full-view distance at most $\epsilon+4\rho$ and $\zeta+6\rho$, respectively. If the original servers were deterministic, only the user's sampling list is needed, and no extra upload is necessary.
\end{lemma}
\begin{proof}
Write the original random choices as one independent user tape, one private tape at each server, and an optional common tape observed by both servers. Conditioning on the common tape makes the three private choices independent. All tapes are chosen independently of $X,i$. A tape determines a pure strategy, meaning the player's deterministic behavior on every possible local history and input. For sampling purposes it is enough to regard a strategy at a fixed input as its finite table of next bits and, in the case of the user, its final output. No restriction is needed on how many random bits the original strategy uses to determine that table.

For a fixed server $s$, database $X$ and pair of targets $i,j$, write $c$ for the common tape and $a$ for that server's private tape. The observed tape law is the same at the two targets. With $V_s$ denoting its local message transcript, the full-view distance equals
\begin{equation}\label{eq:conditional-tv}
 \E_{c,a}\,\TV\bigl(\mathcal L(V_s\mid X,i,c,a),
                            \mathcal L(V_s\mid X,j,c,a)\bigr).
\end{equation}
Indeed, the two joint laws have identical marginals on the observed tapes, so the TV distance is the integral of the conditional TV distances. The conditional laws integrate over the user and opposite server's tapes.

This identity is the reason for keeping the conditional-TV tests in addition to the usual transcript tests. Two protocols could have the same marginal distribution of visible messages while associating those messages very differently with a server's own random tape. If the original tape spaces are not finite, the same identity holds for the conditional probabilities of the finitely many possible transcripts.

We use uniform indices into lists of $2^{b_0}$ samples, allowing repetitions. The lists below are fixed independently of the actual database and target.

\paragraph{Sampling the common tape.}
For each fixed $X,i$, the conditional error given the common tape is a function taking values in $[0,1]$. For each $s,X,i,j$, so is the mean over the private tape in \eqref{eq:conditional-tv} conditional on the common tape. Sample a list of common tapes so that the average of each of these functions differs by at most $\rho$ from its original expectation. Hoeffding's inequality and a union bound give such a list; the estimate of the number of tests below also covers this step. If there is no common tape, omit this sampling.

\paragraph{Sampling the private tapes.}
For each fixed sampled common tape, choose one list of private tapes for each server. Choose a list of user tapes which is the same at every common index, since the user in the original protocol does not observe the common server tape. The lists have the following two properties.
\begin{enumerate}
 \item For each player whose tape is sampled, every fixed $X,i$, and every pair of pure strategies of the other two players at their respective inputs, replacing that player's tape law by its empirical law changes the distribution of the joint transcript and user output by at most $\rho$ in TV.
 \item For each server $s$ and every $X,i,j$, the mean of the conditional transcript distance in \eqref{eq:conditional-tv}, taken over that server's sampled private tape with the common tape fixed, differs from its original mean by at most $\rho$. In these tests the other two private tape laws are still the original ones.
\end{enumerate}
The first property holds for the user list uniformly against all pure strategies of the servers, including all possibilities arising from different common tapes. The user's strategy law is independent of the common tape. Thus the user list can be chosen once, without an additional union bound over common indices. For the servers the finite sampling tasks may be performed separately at each fixed common index. These sampling conditions do not condition on the actual database when selecting an index during a retrieval.

The first family of tests will control replacement of the \emph{unobserved} tapes in a conditional view. The second family controls replacement of the distribution of the \emph{observed} tape over which the conditional distances are averaged. Keeping these two operations separate avoids treating an empirical mixture of transcripts as an approximation of the full view.

Here are details of the size bound. At fixed inputs, each player's pure strategy has at most $2^{C+1}$ Boolean entries if we allow its table to be indexed by full transmitted-bit histories (an upper bound for local histories). The schedule determines which bit is sent at each step, and the final output can be included as an entry at the final history. There are at most $2^{C+1}$ possible joint transcript-and-output strings. A TV test can be expressed as a test of the probability of membership in an arbitrary subset of this output alphabet. Thus the logarithm in natural units of the number of tests in each sampling task, including the $N2^N$ inputs, all pairs of pure strategies, all subsets and all conditional-TV expectations, is bounded by $100(N+2^{C+1})$. To see why no dependence on the number of complete strategy tables over all inputs is needed, first fix $X,i$ and count only strategies at those inputs, then take the union over inputs. All the quantities to be sampled are in $[0,1]$. For each task the failure probability is at most
\[
 2\exp\bigl(100(N+2^{C+1})-2\rho^2 2^{b_0}\bigr)<1.
\]
The inequality follows from $N\le2^n$ and $2\rho^2 2^{b_0}=2^{4C+48n+213}$. This proves the claimed simultaneous existence. The sampled lists can be treated as tables of strategies rather than as literal long random tapes. In particular duplicate entries remain distinct indices.

\paragraph{Error and leakage after sampling.}
At a fixed common tape, the first property gives the same TV bound when the other two strategies are randomized, by averaging the uniform bound against their laws. Replacing the three private laws successively changes the correctness error at any fixed $X,i$ by at most $3\rho$. Replacing the common tape adds at most $\rho$ by the common-tape tests.

For privacy, fix the common tape and a server's own sampled strategy. At either target, replacing the user and opposite server's tape laws changes the joint transcript-and-output law by at most $2\rho$, and hence changes the local transcript law by at most $2\rho$. By the triangle inequality the conditional TV between two targets increases by at most $4\rho$. Averaging over the sampled own tape, the second sampling property adds at most $\rho$ relative to the original mean. The common-tape sampling adds at most another $\rho$. This proves the bound $\zeta+6\rho$. In this argument the sampled indices themselves, not just the possibly repeated strategies, are treated as observed; averaging the conditional distances over all indices is precisely the appropriate full-view calculation.

\paragraph{Deterministic implementation.}
The user draws the common index (if any), both private server indices and its own index, independently and uniformly. It sends each server its own private index and the common index when present. Each server now implements a deterministic function of $X$ and its received messages. It can ignore the sampling index of the other server, which is not sent to it. The newly sent indices were exactly the observed randomness accounted for above. Hence the full-view bounds are unchanged. The concatenated independent user seed has length $b_1\le4b_0$, counting the common index only once, and the two uploads cost at most $2b_0$ bits each. For deterministic original servers the same argument just samples the user's strategy law. This proves the lemma.
\end{proof}

The subsequent reductions use only a deterministic-server protocol with a finite fair user seed. For clarity write its seed length as $b_1$ (pad to at least one bit) and its four communication budgets as $(U_A',U_B',V_A,V_B)$. Its worst errors are denoted $\epsilon_0,\zeta_0$. Under \eqref{eq:repair-threshold}, Lemma~\ref{lem:tapes} yields
\begin{equation}\label{eq:after-sampling}
 \epsilon_0\le2^{-16}D^{-7},\qquad \zeta_0\le2^{-6}D^{-2}.
\end{equation}
These weaker bounds provide ample slack for the next step. All full-view laws at this stage are on a finite alphabet. At fixed $X$, the incoming bit stream of a deterministic server determines all of its replies, so the full-view TV is exactly the TV of the incoming stream.

\section{Interactive conversion: detecting errors with one server}\label{sec:detect}
A replicated server can enumerate all erroneous executions of a deterministic-server protocol. However, the client cannot ordinarily reveal its entire seed to that server: the seed and the local transcript may together identify the target. We give a flagging procedure which detects every erroneous execution while leaking little additional information. Its hash length depends on the local transcript rather than on a uniform lower bound on conditional entropy.

\begin{lemma}[Exact correctness with small leakage]\label{lem:flag}
Suppose a fixed-schedule deterministic-server protocol with a fair $b_1$-bit user seed has worst error $\epsilon_0$ and maximum full-view distance $\zeta_0$. For every integer $L\ge1$, it admits an exactly correct extension with a fair $2b_1$-bit user seed and four added widths
\begin{equation}\label{eq:flagcost}
 \bigl(2b_1,\ n+1,\ \ceil{\log(b_1+1)}+1,\ 1\bigr).
\end{equation}
The maximum distances at $A$ and $B$ of the extended protocol are at most
\begin{align}
 \zeta'_A&\le\zeta_0+\sqrt{(1+(N-1)\zeta_0)/L},\label{eq:flag-a}\\
 \zeta'_B&\le\zeta_0+2(1+2L)N\epsilon_0.\label{eq:flag-b}
\end{align}
\end{lemma}
\begin{proof}
Fix a database $X$ and put $M_1=2^{b_1}$. Let $t$ range over possible incoming streams of server $A$ in the old protocol. For every $i,t$, let $S_{i,t}$ be the set of old seeds giving this stream at target $i$, and put $k_{i,t}=|S_{i,t}|$, $m_t=\max_i k_{i,t}$. Define the set of potentially erroneous seeds at this stream by
\[
 B_t=\{r:\text{for some }i,\ r\in S_{i,t}\text{ and the old output at }(X,i,r)\ne X_i\}.
\]
The sets are fully computable from $X$ and the public protocol by either replicated server.

The set $B_t$ is deliberately a union over targets: the flagging server does not know which target is being retrieved. If the current seed lies in this set then it might have been erroneous at some target compatible with the transcript. We allow such false alarms, provided they remain rare.

Counting erroneous target--seed pairs before taking the union gives
\begin{equation}\label{eq:countbad}
 \sum_t |B_t|\le N\epsilon_0 M_1.
\end{equation}
For a fixed reference target $i_0$, $m_t/M_1\le k_{i_0,t}/M_1+\sum_{i\ne i_0}(k_{i,t}-k_{i_0,t})_+/M_1$. Here $a_+=\max(a,0)$. Therefore
\begin{equation}\label{eq:maxmass}
 \sum_t m_t/M_1\le1+(N-1)\zeta_0,
\end{equation}
using the incoming-stream TV bound for each pair of targets at this word.

For each $t$, choose $K_t=2^{d_t}$ to be the largest power of two at most $\max(1,m_t/L)$. We have $0\le d_t\le b_1$.

The parameter $L$ controls a tradeoff. A larger $L$ means fewer buckets and hence a hash revealing less about the actual seed, but potentially more collisions with erroneous seeds. The choice based on $m_t$ also permits long hashes at common transcripts and very short hashes at rare transcripts. The estimates below use the total mass of these transcript counts, rather than requiring a per-transcript entropy bound.

After executing the old protocol on seed $r$, append the following fixed sequence of messages.
\begin{enumerate}
 \item Server $A$ sends $d_t$, encoded in $\ceil{\log(b_1+1)}$ bits.
 \item Identify $r\in\bits^{b_1}$ with a field element of $\F_{2^{b_1}}$ in a fixed binary basis. The user draws a fresh uniform element $\sigma$ of this field and sends to $A$ its $b_1$-bit representation and the first $d_t$ bits of $\sigma r$, padded to $b_1$ bits. Let $h_{\sigma,t}(r)$ denote the unpadded prefix.
 \item Server $A$ sends the bit $f=1$ if the bucket of the received prefix under this hash intersects $B_t$, and $f=0$ otherwise.
 \item The user sends $B$ the bit $f$ followed by the $n$-bit target name if $f=1$, and a fixed dummy target name if $f=0$. Server $B$ returns the corresponding database bit. The user uses that bit on a flag and the old output otherwise.
\end{enumerate}
We use a fixed $n$-bit encoding of $[N]$, with unused names padded if necessary. The dummy name is a real fixed index. All lengths are fixed, including the padded hash prefix. In particular the other server cannot observe the hash transcript or its length through the schedule. The old seed and the new field element require $2b_1$ independent fair bits. If the old output is wrong then $r\in B_t$, so $f=1$ for every hash. The fallback always supplies the requested bit. If there is no flag then the old output was correct. Thus the new protocol is exact for every seed, not just with high probability. Its added lengths are \eqref{eq:flagcost}.

\paragraph{Privacy at the flagging server.}
For $i,t$ with $k_{i,t}>0$, the old seed conditioned on this stream at that target is uniform on $S_{i,t}$. For any two different seeds $r,r'$, multiplication by uniform $\sigma$ makes $\sigma(r-r')$ uniform on the field. Therefore
\[
 \Pr_\sigma[h_{\sigma,t}(r)=h_{\sigma,t}(r')]=1/K_t.
\]
This is true including $\sigma=0$. Write $p_\sigma$ for the bucket law when the seed is uniform in $S_{i,t}$. Expanding its collision probability gives
\begin{align*}
 \E_\sigma\sum_{j=1}^{K_t}p_\sigma(j)^2
   &=\frac{1}{k_{i,t}}+\frac{1-1/k_{i,t}}{K_t},\\
 \E_\sigma\sum_{j=1}^{K_t}(p_\sigma(j)-1/K_t)^2
   &=\frac{1-1/K_t}{k_{i,t}}.
\end{align*}
Cauchy--Schwarz implies that the joint law of $(\sigma,h_{\sigma,t}(r))$, given $i,t$, is within TV $\frac12\sqrt{K_t/k_{i,t}}$ of a uniform seed $\sigma$ and independent uniform $d_t$-bit prefix. At $K_t=1$ the distance is exactly zero. Define a comparison experiment which first draws the actual old stream at target $i$, then draws this independent pair for the hash extension. The flag and all replies can be computed as the same deterministic functions of the stream, $X$ and the pair. Thus the distance between actual and comparison \emph{full} views at $A$ is at most
\begin{align*}
 \sum_{t:K_t>1,\, k_{i,t}>0}\frac{k_{i,t}}{M_1}
              \frac12\sqrt{\frac{K_t}{k_{i,t}}}
 &\le\frac12\sqrt{\sum_{t:K_t>1}\frac{K_t}{M_1}}\\
 &\le\frac12\sqrt{\frac{1+(N-1)\zeta_0}{L}}.
\end{align*}
The first inequality uses $\sum_t k_{i,t}=M_1$ and Cauchy--Schwarz; the second uses $K_t\le m_t/L$ when $K_t>1$ and \eqref{eq:maxmass}. Given the stream $t$, the comparison uses the same randomized rule for every target. Hence comparison-view distance between targets is at most the old distance $\zeta_0$. Applying the triangle inequality to the two actual views proves \eqref{eq:flag-a}. In particular the proof does not assume that every individual local transcript leaves a large number of possible user seeds.

\paragraph{Privacy at the fallback server.}
At target $i$, write $T_A$ for the old incoming stream at $A$. The joint probability $\Pr_i[T_A=t,\ r\in B_t]$ equals $|S_{i,t}\cap B_t|/M_1$. For each $r\in S_{i,t}\setminus B_t$, the probability over $\sigma$ of a collision with a seed of $B_t$ is at most $|B_t|/K_t$. Summing over streams gives
\begin{align*}
 \Pr_i[f=1]
 &\le\sum_t\frac{|B_t|}{M_1}\left(1+\frac{k_{i,t}}{K_t}\right)\\
 &\le(1+2L)N\epsilon_0.
\end{align*}
For the second inequality, if $m_t<L$ then $K_t=1$ and $k_{i,t}<L$; otherwise $K_t\ge m_t/(2L)$ and $k_{i,t}/K_t\le2L$. Now compare the full view of $B$ to the experiment that always appends the fixed dummy request and its deterministic reply. Coupling using the same old execution, the views differ only if a flag occurs. The distance at each target is at most the displayed probability. Between two targets the comparison views have distance at most $\zeta_0$, giving \eqref{eq:flag-b}. The argument allows arbitrary correlation between the event of flagging at $A$ and the old transcript at $B$.
\end{proof}

Apply Lemma~\ref{lem:flag} to the bounds in \eqref{eq:after-sampling}, with $L=2^8D^4$. At $A$ the additional term in \eqref{eq:flag-a} is at most $\tfrac1{16}D^{-2}\sqrt{1+1/64}$, and at $B$ the additional term in \eqref{eq:flag-b} is at most $2(1+2^9D^4)D\,2^{-16}D^{-7}$. In both cases the total, including $\zeta_0$, is less than $D^{-2}$. The resulting protocol is exactly correct for every seed and has deterministic replies, with maximum full-view distance at most $D^{-2}$ at each database. Its worst budgets, denoted $(H_A,H_B,K_A,K_B)$, are
\begin{equation}\label{eq:flag-budget}
 \begin{aligned}
 H_A&=U_A'+2b_1, & K_A&=V_A+\ceil{\log(b_1+1)}+1,\\
 H_B&=U_B'+n+1, & K_B&=V_B+1.
 \end{aligned}
\end{equation}
Its fair user tape has $b=2b_1$ bits. Although the intermediate protocol may send the requested index to $B$ on a rare flag, this is not yet the final protocol. We next remove its residual leakage exactly.

\section{Interactive conversion: exact two-sided privacy}\label{sec:privacy-repair}
The next reduction applies to any already exactly correct protocol with deterministic servers and a finite fair user tape. It uses a common upper envelope of incoming-stream probabilities. In contrast to an ordinary hidden-guess construction for a single observer, here we must also control a server's view conditional on the guess and correction package that the server itself prepares.

For intuition, suppose an observer would normally see a target-dependent law $P_i$. If a rare event of probability $1/D$ makes it possible to send a different stream of law $R_i$, then a common distribution $P^*$ can be produced by requiring $(1-1/D)P_i+(1/D)R_i=P^*$. Small leakage allows one to choose $P^*$ so that all residual laws are nonnegative. In our setting the rare event is that the opposite server has independently guessed the target and supplied its correct bit. The complication is that each server sees its own guess; the scheme must therefore implement the mixture even after conditioning on that guess and the rest of the server's package.

\begin{lemma}[Two hidden guesses]\label{lem:hidden}
Let an exactly correct deterministic-server protocol have a $b$-bit fair user tape and four budgets $(H_A,H_B,K_A,K_B)$. For every fixed $X$, let $P_{s,i}$ be its incoming-stream law at server $s$. Suppose for both servers and every $X$ that
\begin{equation}\label{eq:envelope-condition}
 \Lambda_s:=\sum_a\max_{i\in[N]}P_{s,i}(a)\le\frac{D}{D-1}.
\end{equation}
Then it can be converted to an exactly correct, perfectly private protocol with deterministic servers, four budgets at most
\begin{equation}\label{eq:guess-cost}
 \bigl(H_A+2b+3n,\ H_B+2b+3n,\ K_A+n+1+2H_B,\ K_B+n+1+2H_A\bigr),
\end{equation}
and only a constant number of additional messages. The condition holds in particular if all original pairwise full-view distances are at most $D^{-2}$.
\end{lemma}
\begin{proof}
Fix the database throughout the argument. Each law $P_{s,i}$ is on $\bits^{H_s}$, with masses that are integer multiples of $2^{-b}$. As in \eqref{eq:maxmass}, comparison to a fixed target yields $\Lambda_s\le1+(N-1)\max_{i,j}\TV(P_{s,i},P_{s,j})$. If the latter distance is at most $D^{-2}$ then $\Lambda_s\le1+(D-1)D^{-2}\le D/(D-1)$.

\paragraph{The residual laws.}
For each side choose a distribution $P_s^*$ with
\[
 P_s^*(a)\ge (1-1/D)\max_i P_{s,i}(a).
\]
Such a distribution exists by \eqref{eq:envelope-condition}: allocate the prescribed pointwise masses and place the leftover on a fixed stream in the union of the supports, using a fixed order. Define
\begin{equation}\label{eq:residual}
 R_{s,i}=D P_s^*-(D-1)P_{s,i}.
\end{equation}
It is nonnegative pointwise and has total mass one. Moreover
\begin{equation}\label{eq:cancel}
 (1-1/D)P_{s,i}+(1/D)R_{s,i}=P_s^*.
\end{equation}
The masses in these laws are dyadic with denominators dividing $2^{b+n}$. Thus $b+n$ fresh fair bits suffice to sample each exactly by an indexed table. We may pad the target alphabet from $[N]$ to $[D]$, define padded database bits to be zero, and set $R_{s,i}=P_s^*$ on padded indices. Replication is used here: either server can enumerate both original roles at its actual database over all user seeds and targets, and compute these exact laws for either side. Their probabilities need not be public independently of the database; it is their computation rule that is public.

\paragraph{Packages and selection.}
Temporarily allow each server $s$ to use fresh independent private randomness for a preliminary package. It samples a label $J_s$ uniformly in $[D]$ and sends the user $J_s$ and $X_{J_s}$ (or the padded bit). In the same package, for the opposite server $t$, it sends two complete incoming streams:
\[
 W_t^0\sim P_t^*,\qquad W_t^1\sim R_{t,J_s},
\]
conditionally independently given its label. Each of these strings has $H_t$ bits. The packages of the two servers are independent at fixed $X$. There is no message between the servers.

In particular the server whose incoming stream will later be replayed does not receive the coins used to sample that stream. This is why it is the opposite server, rather than the receiving server, that prepares it. Sending complete streams is affordable here because the original protocol has a fixed schedule and their lengths are precisely its upload budgets. The user draws an independent ordinary seed for the exact protocol. The subsequent schedule is always the old schedule; both servers ignore their package when implementing their old strategies.

If neither $J_A$ nor $J_B$ equals the target $i$, the user runs the old protocol with the independent seed and uses its output. Otherwise it already has $X_i$ from a hit. It follows the old schedule while ignoring the replies and replaying the incoming stream chosen for each server according to the rule
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition at server $s$ & Incoming stream to $s$ \\
\midrule
$J_s=i$ (including two hits) & $W_s^0$ from the opposite package \\
$J_s\ne i$ and $J_t=i$ & $W_s^1$ from the opposite package \\
\bottomrule
\end{tabular}
\end{center}
Each replay is locally executable: a deterministic server can respond to any incoming stream on the fixed schedule. The two streams need not be jointly realizable in a single honest execution of the old protocol. The user simply sends the prescribed pieces at the prescribed times. On a hit it outputs the guessed bit, regardless of the replay replies. With two hits both guessed bits are equal to the true bit, and both servers receive defaults. With two misses, including padded guesses, the original exact protocol supplies the answer. Thus correctness is pointwise in all seeds and all databases.

\paragraph{Full-view privacy, conditional on the entire own package.}
Fix one server $s$ and condition on all the private coins it used in the preliminary package. At the fixed word, its label, sampled streams and all package contents are determined by these coins, and hence are retained as part of its view. The distribution of those coins does not depend on $i$. The opposite package is independent of them at the fixed database. If $J_s=i$, the incoming stream has law $P_s^*$ no matter whether the other guess hits, because in either case the user takes the opposite server's default. The default has law $P_s^*$ even conditional on the opposite label. If $J_s\ne i$, the opposite guess hits with probability $1/D$, independently of the entire conditioned package. On a miss the incoming stream has law $P_{s,i}$ from the independent ordinary seed; on a hit it has law $R_{s,i}$ from the opposite package. Thus its conditional law is exactly \eqref{eq:cancel}, again $P_s^*$. This equality is valid for every value of the conditioned coins, including the sampled corrective stream that $s$ has prepared for the other server. The output messages of $s$ during the old schedule are deterministic functions of its incoming stream and $X$. Its entire view therefore has the same distribution for all targets. The argument applies independently to both sides. Conditioning merely on the guess, or replaying a dummy at a hit without the residual law on the opposite side, would not establish this assertion.

\paragraph{Removal of server randomness and costs.}
The package coins at each server consist of $n$ bits for the guess and $2(b+n)$ bits for the two stream samples. Instead of drawing these at the server, have the user first send independent fair strings of these lengths to the two servers. The user follows the same selection and replay procedure and uses an independent old seed. The new initial strings were included in the conditioning above, so the full-view proof continues to apply. The servers are now deterministic. All package lengths, including the target labels, guessed bits and both full streams, are charged. The added upload to each side is $2b+3n$, the package download from $A$ is $n+1+2H_B$, and that from $B$ is $n+1+2H_A$. This proves \eqref{eq:guess-cost}. There are only the initial uploads and the package messages in addition to the old schedule.
\end{proof}

\subsection{Completion of the interactive conversion}
Starting from Theorem~\ref{thm:interactive}, apply Lemma~\ref{lem:tapes} to get \eqref{eq:after-sampling}, Lemma~\ref{lem:flag} with $L=2^8D^4$ to get the budgets \eqref{eq:flag-budget}, and Lemma~\ref{lem:hidden} with $b=2b_1$. All its hypotheses hold, as the intermediate full-view distances are at most $D^{-2}$ and correctness is exact for each seed. The final widths are bounded by
\begin{equation}\label{eq:interactive-final}
 \begin{aligned}
  &H_A+4b_1+3n,\
  &H_B+4b_1+3n,\
  &K_A+n+1+2H_B,\
  &K_B+n+1+2H_A.
 \end{aligned}
\end{equation}
Because $b_1\le4b_0=O(C+n)$ and the original $U_A'+U_B'+V_A+V_B$ is $O(C+n)$, their sum is $O(C+n)$. The number of added messages is bounded independently of $N,C$ and the number of original contacts: at most two sampling-index uploads, five flagging and fallback messages, and four initial coin and package messages. The same extended schedule is used on every input and seed, including all hit and miss branches.

For completeness, $n=O(C+1)$ under the hypotheses. Fix all original random tapes for at least the mean success on uniform $X,i$. At a fixed word, list the replies of each resulting deterministic server to every possible complete incoming stream, including arbitrary extensions at irrelevant histories. If the original four budgets were $(U_A,U_B,V_A,V_B)$, the list length is $V_A2^{U_A}+V_B2^{U_B}\le C2^C$. Given these tables and a target, one can simulate the fixed-tape user's execution, since each partial incoming stream determines the corresponding reply prefix. Thus the list permits predictions of all $N$ coordinates with average error at most $\epsilon$. The conditional entropy argument of Proposition~\ref{prop:one-short} yields
\[
 C2^C\ge N(1-h_2(\epsilon)).
\]
As the right-hand factor $1-h_2(\epsilon)$ is bounded below by an absolute positive constant in \eqref{eq:repair-threshold}, the claimed logarithmic lower bound follows. Therefore the interactive conversion has constant-factor total communication overhead. It can change the allocation between uploads and downloads, and does not preserve simultaneity.

All sampling lists are chosen in advance; all database-dependent computations (flag sets, incoming-stream distributions and their residuals) can be carried out from the replicated word. The client receives no database-dependent information before the first charged messages. Exact sampling uses finite fair strings rather than rejection sampling. The theorem is about communication, not the running time of a compiler or of the resulting protocol. It does not extend by this argument to visible adaptive timing, nonreplicated data, malicious servers or symmetric PIR. This proves Theorem~\ref{thm:interactive}.

\section{A one-table characterization}\label{sec:one-table}
Theorem~\ref{thm:sim} has an application to the search for simultaneous protocols with communication below the quadratic logarithmic exponent. We give a characterization that makes no reference to a query distribution and involves only one table of arbitrary functions of the database. Throughout this section $X$ is uniform on $\bits^N$, and for any finite observation $Y$ define the bias
\begin{equation}\label{eq:bias}
 \adv_i(Y)=\E\bigl|\E[(-1)^{X_i}\mid Y]\bigr|.
\end{equation}
It is the optimal signed correlation for predicting $X_i$ from $Y$: conditional on $Y$, choose the sign of the conditional mean, breaking ties in a fixed way. Equivalently, the optimal success probability is $(1+\adv_i(Y))/2$. All mutual informations and entropies below are measured in bits.

Let $B_q:\bits^N\to\bits^w$ for $q\in[M]$ be a table of $M\ge1$ functions, with $u=\ceil{\log M}$. For a list $L$ of at most $t$ pairs $(j,h)\in[N]\times[M]$, write
\[
 T_L(X)=\bigl((X_j,B_h(X)):(j,h)\in L\bigr).
\]
An ordering of the list and padding make its output a bit string of length $t(w+1)$. The list specifies which functions of $X$ are observed; it is not itself a sample depending on the actual word.

\begin{definition}[Deletion criterion]\label{def:deletion}
Fix $0<\lambda,\gamma<1$. The table passes the criterion with parameters $(t,\lambda,\gamma)$ if, for every family of sets $D_q\subseteq[N]$ with $|D_q|\le\lambda N$ for all $q$, there is one list $L$ of at most $t$ examples such that
\begin{equation}\label{eq:deletion}
 \bigl|\{i\in[N]:\exists q\in[M]\ \text{with }i\notin D_q
                  \text{ and }\adv_i(T_L(X),B_q(X))\ge\gamma\}\bigr|>\lambda N.
\end{equation}
\end{definition}
The markings may be coordinated across the table. They depend on the pair $(q,i)$, not on the database word. The list is chosen after all markings are known, must be the same for every counted target, and is independent of $X$. The validating cell can vary with the target. Examples are allowed to use marked incidences. In particular the condition does not merely require that every target have a list of its own.

For a simple illustration of the need for markings, consider the table $B_q(X)=X_q$ for $q\in[N]$. Before any markings, every target can be predicted perfectly using its own cell. But mark $i=q$ at each cell (allowed when $\lambda N\ge1$). At any remaining incidence $(q,i)$, $i\ne q$, the observations in $T_L$ and $B_q$ contain no information about $X_i$ unless $i$ is among the at most $2t$ coordinates explicitly observed in the list. Thus, when $2t\le\lambda N$, this table fails the criterion for every positive $\gamma$. For each marking pattern, one list chosen after the deletion must work for more than $\lambda N$ targets.

\Needspace{13\baselineskip}
\begin{theorem}[One-table equivalence]\label{thm:one-table}
As $N\to\infty$, the following existence statements are equivalent:
\begin{enumerate}
 \item There are simultaneous perfectly private, exactly correct two-server bit PIR protocols of total communication $C=C(N)$ with
 \[\log C=o((\log n)^2).\]
 \item There are tables passing Definition~\ref{def:deletion} with parameters $u,w,t,\lambda,\gamma$ depending on $N$ and
 \[\log(2+u+w+t+1/\lambda+1/\gamma)=o((\log n)^2).\]
\end{enumerate}
One may fix $\lambda=1/4$ and $\gamma=1/2$ in the second statement. The equivalence holds for arbitrary, not necessarily linear, answer functions.
\end{theorem}
We prove both directions quantitatively. The necessity uses the information-increment principle of \cite[Remark~11.10]{ragavan} in a setting where the objects added need not be linear measurements. The sufficiency uses a fractional packing of good incidences and Theorem~\ref{thm:sim}.

The two directions have different tasks. For necessity, one must replace an arbitrary first-server answer by a short list from the second server's table, without losing too many target indices. For sufficiency, one must turn the existence of such lists into a single family of query distributions with common marginals. A witness chosen separately at each target would not by itself provide privacy.

\subsection{Necessity by an information increment}

The increment argument may be understood as learning about a fixed first answer $A$ rather than learning the whole word. Whenever the existing list is insufficient to predict a useful target together with its associated cell, appending the corresponding example reveals a definite amount of information about $A$. Since $A$ has only $v$ bits, this can happen only a bounded number of times.
We will use the elementary inequalities
\begin{equation}\label{eq:info-bias}
 \frac{\adv_i(Y)^2}{2\ln2}\le I(X_i;Y)\le \adv_i(Y).
\end{equation}
Indeed, writing $m(Y)=\E[(-1)^{X_i}\mid Y]$, the information is $\E[1-h_2((1+m(Y))/2)]$. The lower bound follows from the quadratic lower bound on binary relative entropy (Pinsker's inequality) and Jensen's inequality, and the upper bound follows from the chords of the concave binary entropy function between $0,1/2,1$.

\begin{lemma}[Replacing one answer by examples]\label{lem:increment}
Fix a $v$-bit function $A(X)$ and any set $\mathcal U\subseteq[N]\times[M]$ of pairs with $I(X_i;A(X),B_q(X))\ge2\eta$ for a fixed $\eta>0$. There is a list $L$ of at most $\floor{v/\eta}$ examples, all from $\mathcal U$, such that $\adv_i(T_L(X),B_q(X))\ge\eta$ for every $(i,q)\in\mathcal U$.
\end{lemma}
\begin{proof}
Start with an empty observation $T$. While some $(i,q)\in\mathcal U$ has $I(X_i;T,B_q)<\eta$, append $(X_i,B_q)$ to $T$. This operation increases the potential $I(A;T)$ by
\begin{align*}
 I(A;T,B_q,X_i)-I(A;T)
 &=I(A;B_q\mid T)+I(A;X_i\mid T,B_q)\\
 &\ge I(X_i;A,T,B_q)-I(X_i;T,B_q)>\eta.
\end{align*}
Here adding $T$ to the original pair of answers cannot decrease $I(X_i;A,B_q)$. The potential is at most $H(A)\le v$, so the process terminates after at most $\floor{v/\eta}$ steps. When it terminates every pair has information at least $\eta$, and \eqref{eq:info-bias} gives the claimed bias. All choices of pairs are made by evaluating information under the uniform database law, rather than by observing an actual database.
\end{proof}

Now take any simultaneous perfectly private, exactly correct PIR protocol with shorter query on $B$, answer widths $v,w$ and $B$ query alphabet of size $M\le2^u$. If the servers are randomized, fix both server tapes for exact correctness; the query laws are unchanged because the tapes are independent of the user's queries. Denote the two deterministic tables by $A_a,B_q$. Whenever a query pair $(a,q)$ occurs at a target $i$, there is a deterministic decoder for that pair and target which is correct on every database: choose any one seed that gives that query pair. Thus $I(X_i;A_a,B_q)=1$ on every such triple.

Fix any marking family $D_q$ with $|D_q|\le N/4$. Draw a uniform target and the original queries. The $B$ name is independent of the uniform target by perfect privacy, so the probability of a marked incidence $(q,i)$ is at most $1/4$. For each $A$ name $a$, let $J_a$ be the set of targets with some unmarked positive-probability partner $q$ at that name. Every unmarked execution has $i\in J_a$, and $a$ is likewise independent of the target. Hence
\[
 \frac34\le\Pr[i\in J_a]=\E_a\frac{|J_a|}{N}.
\]
There exists an $A$ name with at least $3N/4$ such distinct targets. Fix it and let $\mathcal U$ consist of its unmarked positive-probability pairs $(i,q)$. Apply Lemma~\ref{lem:increment} with $\eta=1/2$. The resulting common list of at most $2v$ examples has bias at least $1/2$ with the corresponding validating cell for each of those targets. This verifies \eqref{eq:deletion} with $\lambda=1/4$, $\gamma=1/2$, and $t=2v$. In fact the examples here are unmarked, although the definition does not require this. The result holds for every marking family; the list may depend on the family but not on the actual word.

The argument also yields a quantitative necessary condition starting with only average correctness and approximate query privacy. This is useful to see why the two errors enter through the same net advantage as in Theorem~\ref{thm:sim}. Fix server tapes for mean success and put $g=1-2\epsilon-\zeta_A-\zeta_B>0$. For a triple $(a,q,i)$ let its score be $\adv_i(A_a,B_q)$. The mean score is at least $1-2\epsilon$, because the optimal predictor can use at least as much information as the original decoder with its state fixed conditional on the queries. More explicitly, conditional on the queries and target the decoder's state is independent of the uniform database, so its randomized prediction cannot exceed the optimal score. The probability of a triple of score at least $g/2$ is at least $1-2\epsilon-g/2$. Any set of incidences assigning at most $h$ targets to each local name has probability at most $h/N+\zeta_s$, by replacing that role's query law at each target by a fixed reference law. Thus after marking up to $\lambda N$ indices per $B$ name, the mass of high-score unmarked triples is at least
\[
 1-2\epsilon-g/2-\lambda-\zeta_B=g/2-\lambda+\zeta_A.
\]
Some $A$ name has high-score unmarked partners for at least $(g/2-\lambda)N$ different targets; otherwise the same incidence estimate at $A$ would contradict this mass bound. Choose $\lambda=g/8$ and $\eta=g^2/16$. By \eqref{eq:info-bias}, high-score pairs have information at least $g^2/(8\ln2)\ge2\eta$. Lemma~\ref{lem:increment} with $\gamma=\eta$ and $t=\floor{v/\eta}$ verifies the test. In particular $(g/2-\lambda)N>\lambda N$. This necessary condition uses only the shorter query alphabet and the two answer widths, but no linearity.

\subsection{Sufficiency by fractional balancing}\label{sec:table-sufficiency}
Let $\mathcal L$ be the finite set of lists of at most $t$ examples. Construct a bipartite graph with vertex sets $\mathcal L$ and $[M]$. There is an edge of colour $i$ between $L$ and $q$ if $\adv_i(T_L,B_q)\ge\gamma$. The corresponding decoder is the optimal bit predictor from the two observations, as in \eqref{eq:bias}.

The deletion criterion says that it is impossible to cover all edges by assigning to each vertex at most $\lambda N$ prohibited colours, covering an edge if its colour is prohibited at either endpoint. To verify the equivalence, fix the prohibited colours $D_q$ at the right vertices. At a left vertex the minimal set of prohibited colours that covers all remaining incident edges is exactly the set counted in \eqref{eq:deletion}. If every such set had size at most $\lambda N$, those sets would complete a cover; conversely a cover would give those bounds. The strict inequality in the criterion rules out precisely this possibility.

Consider the finite linear program
\begin{equation}\label{eq:primal}
 \begin{aligned}
  \text{maximize}\quad &\sum_{(L,q,i)\in E} z_{Lqi} \\
  \text{subject to}\quad
  &\sum_q z_{Lqi}\le r_L &&(L\in\mathcal L,\ i\in[N]),\\
  &\sum_L z_{Lqi}\le s_q &&(q\in[M],\ i\in[N]),\\
  &\sum_L r_L=\sum_q s_q=1,\qquad r_L,s_q,z_{Lqi}\ge0.
 \end{aligned}
\end{equation}
The weights are supported on the coloured edge set $E$ (missing edges have weight zero). This is feasible, for example with all edge weights zero; it is bounded because for each colour the total edge weight is at most one.

The role of $r_L$ and $s_q$ is to reserve the same marginal capacity at each vertex for every target. The weight $z_{Lqi}$ represents the part of the retrieval experiment on which the two answers are known to have sufficient bias. The inequalities allow a separate total weight for each target, rather than imposing success at every target immediately. This is enough because Theorem~\ref{thm:sim} starts with average advantage. The remaining capacity will later be filled with a fair-guess decoder.

Let $Z$ be its optimal value. Its dual, after eliminating the two scalar variables for the simplex constraints, is
\begin{equation}\label{eq:dual}
 \begin{aligned}
  \text{minimize}\quad &\max_L\sum_i c_{Li}+\max_q\sum_i d_{qi}\\
  \text{subject to}\quad &c_{Li},d_{qi}\ge0,\\
  &c_{Li}+d_{qi}\ge1 &&((L,q,i)\in E).
 \end{aligned}
\end{equation}
For example, associate $c_{Li},d_{qi}$ to the two sets of upper bounds in \eqref{eq:primal}. The coefficient of each edge weight in the Lagrangian is nonpositive exactly when the displayed dual edge constraint holds. Maximizing the remaining terms over the two probability simplexes gives the sum of maxima. Equivalently the two scalar dual variables must upper-bound all the respective vertex sums. Finite-dimensional linear programming strong duality applies and both optima are attained.

If the dual value were at most $\lambda N/2$, mark every colour with $c_{Li}\ge1/2$ at its left vertex and every colour with $d_{qi}\ge1/2$ at its right vertex. Each vertex would have at most $\lambda N$ marked colours, since each mark uses at least half a unit of a nonnegative vertex sum of at most $\lambda N/2$. Every edge would be covered by its dual constraint, contradicting the deletion criterion. Hence
\begin{equation}\label{eq:lp-value}
 Z>\lambda N/2.
\end{equation}

Take an optimal solution of \eqref{eq:primal}. For a target $i$, use $z_{Lqi}$ as a subprobability joint law on the two requests. Its marginals are bounded by $r_L,s_q$. Write $Z_i=\sum_{L,q} z_{Lqi}$. Both residual marginals have mass $1-Z_i$; if this is positive, complete the law using their product divided by $1-Z_i$. If it is zero, no completion is needed. The completed joint law at every target has exactly the common full marginals $r,s$. The user remembers whether it drew an edge from the original subprobability part or from the completion. For the edge part it uses the corresponding optimal predictor; for the completion it guesses fairly. The first server returns $T_L(X)$, and the second returns $B_q(X)$; both requests are simultaneous. On a uniform database and target, the signed advantage is at least $\gamma Z/N>\lambda\gamma/2$. The requests and the choice of branch are independent of the database. This intermediate distribution need not be realized by an exact fair-bit sampler; the balancing and sampling proof of Theorem~\ref{thm:sim} applies to it directly.

The first answer has $t(w+1)$ bits, the second has $w$ bits, and the second request has width $u=\ceil{\log M}$. The first request may be much longer, since it encodes a list. Applying Theorem~\ref{thm:sim} yields a perfectly private, every-seed correct simultaneous protocol whose four widths are at most
\begin{equation}\label{eq:table-cost}
 O\!\left(\frac{n}{(\lambda\gamma)^2}\right)
 \bigl(u+n,\ u+n,\ t(w+1)+1,\ w+1\bigr).
\end{equation}
All probabilities are made exact in the output protocol by its power-of-two matching representation and graph lift. The cost is independent of how expensive it is to find a witness list after a particular marking. It also does not require the table to be succinctly represented or efficiently evaluated.

\subsection{The communication scale}
We now finish Theorem~\ref{thm:one-table}. If the first existence statement holds, the necessity argument gives $u,w\le C$ and $t\le2C$ with fixed $\lambda=1/4$, $\gamma=1/2$. The required bound on the logarithm of the parameter sum follows. Conversely, put $R=2+u+w+t+1/\lambda+1/\gamma$. From \eqref{eq:table-cost}, the total perfect communication is bounded by a polynomial in $n$ and $R$ with absolute degree and constants. Consequently
\[
 \log C=O(\log n+\log R)=o((\log n)^2)
\]
under the second existence statement. This establishes equivalence, including the claim that the two thresholds can be fixed. The same table passing a weak threshold need not pass the stronger fixed thresholds; the argument for the fixed thresholds can construct a different table via an intermediate PIR protocol. The remaining constructive problem is to find a short-name, short-answer table with short witness lists at the stated scale, not simply a table with many good pairs before deletion.

\section{Conclusion}
The reductions separate several requirements that are usually imposed together in the design of PIR protocols. For simultaneous retrieval, it is enough to obtain positive net advantage and one short request, at the price of the explicit logarithmic overhead at fixed advantage. For interactive retrieval with sufficiently small worst-case errors, exact correctness and privacy can both be restored with constant-factor total communication overhead, provided additional contacts are allowed.

The one-table criterion gives another way to approach the simultaneous communication problem: it suffices to seek answer functions and short lists of examples which remain useful after the prescribed deletions. It remains open within this work to construct tables at the smaller communication scale. Likewise, neither reduction ensures efficient local computation or preserves algebraic restrictions such as linearity. Establishing comparable reductions under such restrictions is a separate question.

\section*{Disclosure of AI use}
GPT-6.3 Astra carried out most of the mathematical research, including the development of the constructions and proofs, and assisted with preparation of the manuscript.

\Needspace{10\baselineskip}

\end{document}